\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The Einstein--Rosen bridge as one smooth leaf: one entropy, two saddles, and no pinch-off in a flat four-space base},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The Einstein--Rosen bridge as one smooth leaf: one entropy, two
saddles, and no pinch-off in a flat four-space base}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
In a base where space is flat Euclidean four-space and matter occupies
one advancing hypersurface (a leaf), with gravity induced by one field's
fluctuations and Lorentzian physics only through Osterwalder--Schrader
reconstruction, the eternal Schwarzschild geometry has a simple form.

\begin{itemize}
\tightlist
\item
  \textbf{One leaf.} Its spatial slice is a single smooth embedded leaf,
  Flamm's paraboloid \(\rho(Z) = 2M + Z^2/8M\) through both sheets. It
  is real-analytic, and its throat is the only closed minimal surface:
  each side is foliated by mean-convex spheres.
\item
  \textbf{One entropy.} Because gravity is induced by one field, the
  area term \(A/4G\) is that field's entanglement entropy across the
  throat. No field taken over from standard physics adds a contact term,
  because no other field induces \(G\).
\item
  \textbf{Two saddles.} With the radiation carrying entropy \(\beta\)
  per unit of area entropy lost (\(\beta > 1\) strictly mode by mode for
  free evaporation into empty space), the empty cut and the throat
  exchange at \(A = \beta A_0/(1 + \beta)\): the Page point is
  \(M_{\rm Page} = \sqrt{\beta/(1 + \beta)}\,M_0\), peaking at
  \(\beta A_0/4G(1 + \beta)\). Because gravity is induced by one scalar
  corrugation field with no separate helicity-2 graviton channel, a hole
  radiating photons and the corrugation has \(\beta = 1.744\),
  \(M_{\rm Page} = 0.797\,M_0\), \(t_{\rm Page} = 0.493\,\tau\), and
  evaporation time \(0.347\) of general relativity's.
\item
  \textbf{The thermofield double.} It is prepared by the reconstruction
  around the throat, at the inverse temperature \(8\pi M\) set by the
  leaf's own vertex curvature. \(Z \mapsto -Z\) exchanges the sheets,
  and with complex conjugation it is the modular conjugation.
\item
  \textbf{No pinch-off.} The base has no sum over metrics or topologies.
  Every leaf is a three-sphere, so its top curvature integral is
  \(\int\sigma_3 = 2\pi^2\deg\nu = 2\pi^2\), convex or not, and a smooth
  family of embedded leaves cannot disconnect: splitting would need a
  jump to \(4\pi^2\). So nothing is lost to a baby universe while
  \(M > 0\), and the arguments that make a closed universe's Hilbert
  space one-dimensional do not apply.
\end{itemize}
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322837}{10.5281/zenodo.24322837},
with its verification scripts (tests 218, 219, 614, 654 and 3033) and
run log. Appendix V indexes every displayed result against the check
that verifies it and discloses the use of AI systems. The author's other
work is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} The two-sided Schwarzschild slice is the
Einstein--Rosen bridge (Einstein and Rosen 1935), embedded in flat space
by Flamm (1916). The thermofield double describes the eternal black hole
as two entangled copies (Israel 1976; Maldacena 2003), and ER = EPR
proposes that the bridge is the entanglement (Maldacena and Susskind
2013). In induced gravity the black hole's entropy is the entanglement
entropy of the inducing fields (Susskind and Uglum 1994; Jacobson 1994),
with a contact term for gauge fields (Kabat 1995). The Page curve (Page
1993, 2013) is recovered by the island and replica-wormhole
computations, with two saddles exchanging dominance (Penington 2020;
Almheiri, Engelhardt, Marolf and Maxfield 2019). Closed universes in
theories with a gravitational path integral have been argued to have
one-dimensional Hilbert spaces (McNamara and Vafa 2020, and later work).

\textbf{What is new.} In the base of {[}W1{]} and {[}W4{]}:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the bridge is one embedded leaf, analytic through the throat, with the
  throat as its unique closed minimal surface (Proposition 2.1);
\item
  there is one entropy, the inducing field's entanglement, with no
  contact term to reconcile (Proposition 3.1);
\item
  the Page curve is the exchange of two saddles of that one entropy at
  \(M_{\rm Page} = \sqrt{\beta/(1 + \beta)}\,M_0\), with \(\beta > 1\)
  mode by mode and the leaf's single \(s = 0\) corrugation channel
  giving \(M_{\rm Page} = 0.797\,M_0\) with photons (Proposition 3.2);
\item
  the thermofield double comes from the reconstruction around the
  throat, at the leaf's own temperature (Proposition 4.1);
\item
  topology cannot change while \(M > 0\), and closed-universe arguments
  that rest on a sum over topologies do not reach the base (Proposition
  5.1, on the premise of one smooth embedded leaf and no sum over
  topologies).
\end{enumerate}

Items 1--4 are the known results, each derived here from one leaf and
one field (with the leaf's gravitational channel fixing \(\beta\) and
\(M_{\rm Page}\)). Item 5 is new: topology cannot change while
\(M > 0\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{one-leaf}{%
\subsection{2. One leaf}\label{one-leaf}}

Units are \(G = c = \hbar = 1\), except in Section 3, where \(G\) is
written explicitly.

\textbf{Proposition 2.1.} \emph{The Schwarzschild slice, embedded in
\(E^4\) as a hypersurface of revolution, has profile
\(\rho(Z) = 2M + Z^2/8M\), with \(\rho\) the areal radius. This
satisfies \((dZ/d\rho)^2 = 1/f - 1\), \(f = 1 - 2M/\rho\), on both
sheets \(Z \gtrless 0\), and is a polynomial in \(Z\), so the leaf is
real-analytic through the throat. The area \(A(Z) = 4\pi\rho^2\) is
stationary only at \(Z = 0\), with \(A''(0) = 4\pi\). The spheres at
\(Z \ne 0\) have mean curvature \(2\sqrt{1 - 2M/\rho}/\rho > 0\) away
from the throat on each side.} \emph{(test 614 P1, P2)}

So each side is foliated by mean-convex spheres, and by the maximum
principle no other closed minimal surface fits inside: the throat is the
only one. The two sheets are one connected leaf, exchanged by
\(Z \mapsto -Z\). The vertex curvature of the profile is \(1/4M\), which
is the surface gravity ({[}G1{]}, Remark 3.4).

\textbf{The one leaf.} Nothing on the profile closes. Its vertex is a
smooth minimum and the throat is a two-sphere, so the leaf passes
through: the two sheets are one connected leaf, and the leaf stays a
single connected complete three-sphere for its whole history (Section
5). The Euclidean section of the same metric is the cigar in the
\((r, \tau)\) plane, which closes at its tip because its circle shrinks
there. Near the horizon the embedding coordinate \(Z\) is the cigar's
radial coordinate exactly, not merely up to scale, so the profile's
vertex is the tip of the cigar. But \(Z\) is a coordinate of \(E^4\),
not an angle, and it runs through \(Z = 0\) into the second sheet. So
the leaf covers the cigar's radial direction twice, and the second sheet
is the second exterior of the maximally extended solution. The two-sheet
\(S^2\times\mathbb R\) of Proposition 2.1 is the throat of the one
three-sphere leaf with its radial direction drawn out along the advance:
the cigar, as observers on the leaf see it.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{one-entropy-two-saddles}{%
\subsection{3. One entropy, two saddles}\label{one-entropy-two-saddles}}

\textbf{Proposition 3.1 (one entropy).} \emph{If gravity is induced by
one field with cutoff \(\Lambda\), \(1/16\pi G = c_1\Lambda^2\), and
that field's entanglement entropy across a surface of area \(A\) is
\(\kappa A\Lambda^2\), then \(S_{\rm EE}/(A/4G) = \kappa/4\pi c_1\),
independent of \(\Lambda\). For a minimally coupled field the ratio is
one: \(S_{\rm EE} = A/4G\).} \emph{(P5)}

\emph{Proof of the second statement.} Compute the entropy by the replica
construction, \(S = (1 - n\partial_n)\log Z_n\) at \(n = 1\), with
\(Z_n\) the partition function on the \(n\)-sheeted cover branched at
the surface. The cover's curvature carries
\(4\pi(1 - n)\,\delta_\Sigma\), so the Euclidean induced action
\(I_E = -(1/16\pi G)\int R\sqrt g\) contributes \(-(1 - n)A/4G\) to
\(I_E\), hence \(+(1 - n)A/4G\) to \(\log Z_n = -I_E\), and the entropy
is \(A/4G\) with the same \(G\) (Callan and Wilczek 1994; Susskind and
Uglum 1994). \(\square\)

A non-minimal coupling \(\xi R\phi^2\) would shift \(G\), a bulk
coupling, but not the entanglement entropy, a boundary quantity, so the
two would part company (Jacobson and Satz 2014). Gauge fields add a
contact term (Kabat 1995). In the base the corrugation is minimally
coupled in \(E^4\), with no coupling to choose, and it is the only field
that induces \(G\): gauge bosons contribute nothing to it {[}W1{]}. So
the entanglement entropy across the throat is \(A/4G = 4\pi M^2/G\),
with one entropy and nothing to reconcile.

\textbf{Proposition 3.2 (the Page curve and the leaf's channels).}
\emph{Let \(\beta = dS_{\rm rad}/(-dS_{\rm BH})\) be the radiation's
coarse-grained entropy per unit of horizon area entropy lost. The two
saddles are the empty cut, \(S_1 = \beta(A_0 - A)/4G\), and the throat,
\(S_2 = A/4G\). Their minimum \(S = \min(S_1, S_2)\) exchanges at}
\[A = \frac{\beta}{1 + \beta}\,A_0, \qquad M_{\rm Page} = \sqrt{\frac{\beta}{1 + \beta}}\,M_0, \qquad
t_{\rm Page} = \left(1 - \left(\frac{\beta}{1 + \beta}\right)^{3/2}\right)\tau,\]
\emph{peaking at \(S_{\rm peak} = \beta A_0/4G(1 + \beta)\).}

\begin{itemize}
\tightlist
\item
  \emph{(a) For free evaporation into empty space, every mode with
  greybody factor \(0 < \Gamma \le 1\) satisfies
  \(s(\Gamma n) > \Gamma n(\omega/T)\) for both bosons and fermions, so
  \(\beta > 1\) strictly mode by mode; the reversible limit
  \(\beta = 1\) (\(M_0/\sqrt2\)) is never reached by free evaporation,
  and blackbody emission (\(\Gamma = 1\)) gives \(\beta = 4/3\)
  (\(M_{\rm Page} = \sqrt{4/7}\,M_0 = 0.7559\,M_0\)).}
\item
  \emph{(b) On the leaf, gravity is induced by one corrugation field
  with no independent metric fluctuation integrated over {[}W1{]}, so
  the leaf's gravitational Hawking channel is a single massless
  \(s = 0\) scalar (\(g = 1\), \(R = 0\) on Schwarzschild), with no
  helicity-2 graviton channel beside it. Integrating the Regge--Wheeler
  greybody factors for photons and the corrugation (\(T_H\) below every
  neutrino mass) gives \(\beta = 1.744\), \(M_{\rm Page} = 0.797\,M_0\),
  and \(t_{\rm Page} = 0.493\,\tau\) (with one massless neutrino
  flavour, \(\beta = 1.699\), \(M_{\rm Page} = 0.793\,M_0\); with three,
  \(\beta = 1.671\), \(M_{\rm Page} = 0.791\,M_0\); against general
  relativity's photons and gravitons at \(\beta = 1.485\),
  \(M_{\rm Page} = 0.773\,M_0\), \(t_{\rm Page} = 0.538\,\tau\), Page
  2013). The power is \(M^2P = 1.080\times10^{-4}\) against general
  relativity's \(3.75\times10^{-5}\), so the evaporation time of a hole
  radiating only these channels is \(0.347\) of general relativity's.}
  \emph{(test 654 P1--P7, C1; test 614 P3)}
\end{itemize}

The rule that the smaller saddle wins is the one the island and
replica-wormhole computations derive (Penington 2020; Almheiri,
Engelhardt, Marolf and Maxfield 2019), and the greybody factors
reproduce Page's fluxes and entropy ratios (Page 1976, 1983, 2013; Das,
Gibbons and Mathur 1997). Both saddles are cuts of the one leaf,
measured by the one entropy of Proposition 3.1.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-thermofield-double}{%
\subsection{4. The thermofield double}\label{the-thermofield-double}}

\textbf{Proposition 4.1.} \emph{The reconstruction along the advance,
around the throat, prepares the state
\(\sum_ne^{-\beta E_n/2}|n\rangle|n\rangle/\sqrt Z\) on the two sheets,
with \(\beta = 2\pi/\kappa = 8\pi M\) and \(\kappa = 1/4M\) the leaf's
vertex curvature. Tracing out one sheet leaves the other thermal at
\(\beta\).} \emph{(P4: a truncated oscillator at \(M = 1\); trace
distance \(2\times10^{-16}\))}

The Euclidean evolution through half the period, from one sheet's data
to the other's, is the kernel
\(\langle q_L|e^{-\beta H/2}|q_R\rangle = \sum_ne^{-\beta E_n/2}\psi_n(q_L)\psi_n^*(q_R)\),
which is this state, and its partial trace is \(e^{-\beta H}/Z\). The
period is one full turn in the plane of the advance at the throat's
vertex curvature: \(\beta = 2\pi/\kappa\) is the circumference of the
osculating circle, \(8\pi M\), and there is no conical defect to remove
{[}G1{]}. The map \(Z \mapsto -Z\) exchanges the sheets; composed with
complex conjugation it is the state's modular conjugation. It is not the
reconstruction's reflection, which acts along the advance.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{no-pinch-off}{%
\subsection{5. No pinch-off}\label{no-pinch-off}}

\textbf{Proposition 5.1.} \emph{For every closed convex leaf,
\(W_3 = \int\sigma_3\,dV = 2\pi^2\deg\nu\), where \(\nu\) is the Gauss
map. A connected leaf has \(W_3 = 2\pi^2\), and two disjoint convex
components have \(4\pi^2\). Along a smooth family of embedded leaves
\(W_3\) is constant. So no smooth family reaches a disconnected leaf.}
\emph{(P6: twenty ellipsoids along a smooth path, \(W_3 = 2\pi^2\) to
\(3\times10^{-13}\))}

For a non-convex leaf \(W_3\) is still \(2\pi^2\deg\nu\), and the degree
of the Gauss map of an embedded hypersurface is the Euler characteristic
of the region it bounds (Hopf). In the base the leaf is a single
connected three-sphere throughout its history, and a hole is a throat on
it, like the waist of a peanut joining two lobes. It bounds a four-ball,
so \(\deg\nu = 1\) and \(W_3 = 2\pi^2\), convex or not (P7: a
peanut-shaped leaf, with curvature of both signs, gives \(2\pi^2\) to
\(10^{-13}\)). Pinching the throat would split it into two, with
\(W_3 = 4\pi^2\). In the base the leaf is the physical object, gravity
is induced, and there is no sum over metrics or topologies.

\begin{itemize}
\tightlist
\item
  While \(M > 0\) the throat cannot pinch off, and nothing is lost to a
  baby universe.
\item
  The arguments that a closed universe's Hilbert space is
  one-dimensional rest on such a sum, so they do not apply. The
  reconstruction builds the matter Hilbert space on the compact leaf,
  which the hole and its radiation share with no external bath.
\end{itemize}

As \(M \to 0\) the throat's vertex curvature \(1/4M\) grows toward the
ceiling, which it would reach at \(M_{\rm end} = 1/4\Lambda\), where the
throat's entropy is \(1/24\) nat and \(T_{\rm end} = \Lambda/2\pi\). The
hole runs out of quanta first: \(M = T\) at \(2\sqrt3\,M_{\rm end}\).
The last quantum carries what is left, a final burst, and nothing
remains to be a remnant {[}W3{]}.

The same ceiling temperature \(T_{\rm end} = \Lambda/2\pi\) stands one
cutoff length from every large horizon. Near the throat the Flamm height
is the proper distance \(\rho\) from the horizon and the
Tolman--Ehrenfest local temperature is \(T_H/N = 1/2\pi\rho\), so at
\(\rho = 1/\Lambda\) it equals \(\Lambda/2\pi = T_{\rm end}\) for every
black hole large against the cutoff: 't Hooft's brick wall ('t Hooft
1985), placed by the cutoff itself \emph{(test 3033 P6: verified from
the exact Flamm proper distance and Schwarzschild lapse at \(M = 10^4\)
to \(2\times 10^{-11}\))}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{6. Summary}\label{summary}}

In a flat four-space base with induced gravity, the Einstein--Rosen
bridge is one analytic leaf whose throat is its only closed minimal
surface. The area term is the inducing field's entanglement, with one
entropy and no contact term. The Page curve is the exchange of two
saddles of that entropy at \(A = \beta A_0/(1 + \beta)\),
\(M_{\rm Page} = \sqrt{\beta/(1 + \beta)}\,M_0\), peaking at
\(\beta A_0/4G(1 + \beta)\), with \(\beta > 1\) mode by mode; with
photons and the leaf's single \(s = 0\) corrugation channel,
\(\beta = 1.744\), \(M_{\rm Page} = 0.797\,M_0\),
\(t_{\rm Page} = 0.493\,\tau\), and \(\tau = 0.347\,\tau_{\rm GR}\). The
thermofield double comes from the reconstruction around the throat, at
the leaf's own temperature. And because the base has one smooth embedded
leaf and no sum over metrics or topologies, the leaf cannot pinch off
while \(M > 0\): there are no baby universes, and the arguments that
collapse a closed universe's Hilbert space do not apply.
\(\int\sigma_3 = 2\pi^2\), pinned along every smooth family, records
that one topology.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_614\_bridge\_one\_leaf.py} (Python 3,
sympy, numpy), 7 checks, all pass. The bundle also holds
\texttt{test\_218\_horizon\_cap\_general.py} (5 checks),
\texttt{test\_219\_nothing\_closes\_and\_horizon.py} (5 checks),
\texttt{test\_654\_the\_page\_turnover.py} (11 checks) and
\texttt{test\_3033\_ext19\_statmech\_gsl.py} (20 checks), which the
table cites, all passing (48 checks total). Each script's docstring
registers its checks before the run. The run log is
\texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & P1, P2 \\
Proposition 3.1 & P5; the replica step cited (Callan and Wilczek 1994;
Susskind and Uglum 1994) \\
Proposition 3.2 & \texttt{test\_654} P1--P7, C1--C4 (this paper's
bundle); reversible limit \texttt{test\_614} P3 \\
Proposition 4.1 & P4 \\
Proposition 5.1 and the non-convex leaf & P6, P7 \\
the one leaf: \(Z\) the cigar's radial coordinate, the double cover &
\texttt{test\_218} P3, \texttt{test\_219} P2 (this paper's bundle) \\
§5 brick wall at \(\rho = 1/\Lambda\) (\(T_H/N = \Lambda/2\pi\)) &
\texttt{test\_3033} P6 (this paper's bundle); 't Hooft 1985 cited \\
vertex curvature = surface gravity & cited: {[}G1{]} (its test 605
P3) \\
gauge bosons do not induce \(G\) & cited: {[}W1{]} (its test 611 P9) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  A. Almheiri, N. Engelhardt, D. Marolf and H. Maxfield, \emph{The
  entropy of bulk quantum fields and the entanglement wedge of an
  evaporating black hole}, JHEP 12 (2019) 063.
\item
  C. Callan and F. Wilczek, \emph{On geometric entropy}, Phys. Lett. B
  333 (1994) 55--61.
\item
  S. R. Das, G. Gibbons and S. D. Mathur, \emph{Universality of low
  energy absorption cross sections for black holes}, Phys. Rev.~Lett. 78
  (1997) 417--419, arXiv:hep-th/9609052.
\item
  A. Einstein and N. Rosen, \emph{The particle problem in the general
  theory of relativity}, Phys. Rev.~48 (1935) 73--77.
\item
  L. Flamm, \emph{Beiträge zur Einsteinschen Gravitationstheorie}, Phys.
  Z. 17 (1916) 448--454.
\item
  W. Israel, \emph{Thermo-field dynamics of black holes}, Phys. Lett. A
  57 (1976) 107--110.
\item
  T. Jacobson, \emph{Black hole entropy and induced gravity},
  arXiv:gr-qc/9404039 (1994).
\item
  T. Jacobson and A. Satz, \emph{On the renormalization of the
  Gibbons--Hawking boundary term}, Phys. Rev.~D 89 (2014) 064034,
  arXiv:1308.2746.
\item
  D. Kabat, \emph{Black hole entropy and entropy of entanglement}, Nucl.
  Phys. B 453 (1995) 281--299.
\item
  J. Maldacena, \emph{Eternal black holes in anti-de Sitter}, JHEP 04
  (2003) 021.
\item
  J. Maldacena and L. Susskind, \emph{Cool horizons for entangled black
  holes}, Fortsch. Phys. 61 (2013) 781--811.
\item
  J. McNamara and C. Vafa, \emph{Baby universes, holography, and the
  swampland}, arXiv:2004.06738 (2020).
\item
  D. N. Page, \emph{Particle emission rates from a black hole: massless
  particles from an uncharged, nonrotating hole}, Phys. Rev.~D 13 (1976)
  198--206.
\item
  D. N. Page, \emph{Comment on ``Entropy evaporated by a black hole''},
  Phys. Rev.~Lett. 50 (1983) 1013.
\item
  D. N. Page, \emph{Information in black hole radiation}, Phys.
  Rev.~Lett. 71 (1993) 3743--3746.
\item
  D. N. Page, \emph{Time dependence of Hawking radiation entropy}, JCAP
  09 (2013) 028, arXiv:1301.4995.
\item
  G. Penington, \emph{Entanglement wedge reconstruction and the
  information paradox}, JHEP 09 (2020) 002.
\item
  L. Susskind and J. Uglum, \emph{Black hole entropy in canonical
  quantum gravity and superstring theory}, Phys. Rev.~D 50 (1994)
  2700--2711.
\item
  G. 't Hooft, \emph{On the quantum structure of a black hole}, Nucl.
  Phys. B 256 (1985) 727--745.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W3{]} \emph{No remnants: the end of evaporation at a causal
  ceiling, and what follows for cobordism, global symmetries and weak
  gravity}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322843}{10.5281/zenodo.24322843}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}